\documentclass[a4paper,11pt]{article}
\usepackage[margin=26mm,top=27mm,bottom=27mm,headheight=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,graphicx,fancyhdr,array,tabularx}
\usepackage{xcolor}
\definecolor{ink}{RGB}{20,67,86}
\definecolor{soft}{RGB}{240,245,247}
\usepackage[pdfencoding=auto,colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Recovering six fitted quark masses from Wilson pion correlations},pdfauthor={Luka Buttigan}}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\SU}{\mathrm{SU}}

\newcommand{\bp}{\bar\psi}
\newcommand{\lat}[1]{\langle #1\rangle_{a}}
\newcommand{\adj}{^{\sharp}}
\newcommand{\Pz}{P^{\rm loc}}
\newcommand{\zs}{z_6}
\newcommand{\za}{z_A}
\newcommand{\zp}{z_P}
\newcommand{\site}{\mathrm{site}}
\newcommand{\qsrc}[2]{\href{https://github.com/yang-mills-group/OpenAI-QCD-20261104/blob/53f81cafe5cb9cd18cd0d5b49b8364cce50a0fe7/proof/YM/#1.lean}{#2}}
\newcommand{\reviewlink}[2]{\href{https://github.com/yang-mills-group/QCD/blob/9b2971888b9d525431bdb398ae2cb3ac33bf28e5/#1}{#2}}
\newcommand{\ms}[2]{\href{https://github.com/yang-mills-group/OpenAI-informal-20261115/blob/main/continuum-yang-mills-theory.pdf\#page=#1}{#2}}
\newcommand{\dn}[1]{\texttt{\small\detokenize{#1}}}
\newcommand{\refsrc}[2]{\qsrc{#1}{\dn{#2}}}
\newcommand{\point}[1]{\begin{center}\setlength{\fboxsep}{10pt}\colorbox{soft}{\parbox{\dimexpr\linewidth-20pt\relax}{\color{ink}#1}}\end{center}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{cor}[theorem]{Corollary}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\bfseries\fontsize{19}{22}\selectfont
Recovering six fitted quark masses\\from Wilson pion correlations\par}
\medskip
{\large Luka Buttigan\par}
\smallskip
\href{mailto:luka.buttigan@outlook.com}{\texttt{luka.buttigan@outlook.com}}
\end{center}

\begin{abstract}
A continuum construction of six-flavor QCD defines its masses using
calibrated axial currents and pseudoscalar densities. A calibrated
density can contain derivatives. Can a lattice measurement using
a pion field at a single site recover the same masses?
We give a prescription that fixes the units at one distance and
measures at another. On a common allowed sequence, the local
pion and the symmetric Wilson axial link give the original
numerator and denominator for all fifteen flavor pairs. The
denominators have a common positive lower bound in modulus.
On every sequence satisfying the original specification, a
simpler formula uses only two values of the time component
of the site current and a weighted sum of pion correlations.
A separate measurement uses a site current and a centered
difference of one lattice step. We prove its convergence
in Lean, including the signs of both normalization factors.
For the link, we subtract the Wilson breaking term using two
equations of motion. A box estimate then controls the error at
the measurement point. The link argument combines written
proofs with a formal reduction. Both results use estimates
from the archived construction.
\end{abstract}

\section*{What is being measured?}

There are two distances in this experiment. At the first one,
we compare two ways to put a pion into a correlation function.
One is the operator specified by the construction. The other
is the ordinary quark bilinear at a site. This fixes the
multiplicative factor for the ordinary pion. At the second
distance, we measure the divergence of an axial current using
that pion as our detector. The procedure never takes the
desired quark mass as an input.

This is the ordinary-pion comparison in the
\reviewlink{docs/informal-part-VI-review-r02.pdf\#page=8}{Part VI review, Q9}
and in \ms{877}{Section 108.7} of the combined manuscript
\cite{review,combined}. By a pion we mean the charged
pseudoscalar operator used in the test. The result concerns
correlations at fixed physical separations. It does not require
a one-particle pole. The masses are the six fitted parameters
in the calibration of the construction. Converting them to
a conventional mass scheme would require further information.

The difficult part is a derivative. Two values of a correlation can
each be very accurate and still give a poor difference quotient.
For instance, errors $a$ and $-a$ in values a distance $2a$
apart change the quotient by one. The construction already
controls some lattice differences before the last steps of
its proof. We retain those estimates and use them for the
site measurement. For the link we use the lattice equation
of motion and an average over a box. We also show what can
be recovered from the original existence statement alone.
For readers interested mainly in measuring the masses,
Section~\ref{s:radial} gives a formula using only the time
component of the current at two fixed distances.

\section{The experiment and the results}\label{s:main}

\paragraph{The continuum data.}
Use the six-flavor $\SU(3)$ Wilson theory of
\cite{archive}, revision \dn{53f81ca}. Its
\qsrc{Massive/Target/Statement}{specification} gives a single
sequence of lattices of spacings $a\to0$ and increasing physical
periods. Write $S$ for the limiting ordered correlations and
$\sharp$ for the reflection adjoint in the time direction.
All expectation values on the lattice use the original normalized
signed integral, with the six sea flavors included. We never
replace the determinant by its absolute value.

Fix an ordered pair $i\ne j$. Write $A_\nu$ for the calibrated
axial current and $P_8$ for the original calibrated pseudoscalar.
The subscripts refer to the weight assigned to a field. In the
terminology of the construction this is the horizon. Two spin
letters cost six, and one derivative costs two more. At horizon
six a charged pseudoscalar is a multiple of the site bilinear.
At eight the label space allows a derivative on either spin
letter. Use the specified directional normalization for $A_\nu$
and the isotropic normalization for $P_8$ in
\qsrc{Massive/Target/Physics}{\dn{MassFields}}.

Let $e$ denote the time direction. The identities of the target
give, for $t>0$,
\begin{align}
  D(t)&=S(P_8\adj(0),P_8(te)), \label{e:D}\\
  \sum_\nu\partial_{y_\nu}S(P_8\adj(0),A_\nu(y))\big|_{y=te}
       &= b_{ij}D(t),\qquad b_{ij}=b_{ji}>0 . \label{e:b}
\end{align}
We prove $D(t)>0$ below. All readings here precede the
pair-dependent finite change of density units in
\ms{876}{Eq.~(108.17)}. The all-pairs loss of the archive
has the unique solution
\begin{equation}\label{e:fit}
 m_i=\frac14\sum_{j\ne i}b_{ij}
           -\frac1{20}\sum_{p<q}b_{pq}.
\end{equation}
Indeed, for the sum over ordered pairs the normal matrix is
$8I+2\mathbf1\mathbf1^{\mathsf T}$. These are the masses to
be recovered. The other issue in Q9, the effect of using just
six pair equations, is studied in \cite{fits}.

\paragraph{The measurements on the lattice.}
Fix the reference length as one. In formulas such as $2e$ we
give physical positions. In a lattice difference $x+\hat\nu$
means a step of physical length $a$. The reciprocal spacing is
an integer. Thus $e$ and $2e$ themselves are lattice positions.
Define the ordinary local fields
\[
  \Pz=\bp_i\gamma_5\psi_j,\qquad
  B_\nu=\bp_i\gamma_\nu\gamma_5\psi_j.
\]
Use dimensionless spinors. In particular the lattice time
adjoint of $\Pz_{ij}$ at the origin is $-\Pz_{ji}$.
Let $P_{8,a}$ denote the prescribed lattice representative
of $P_8$. Put
\begin{equation}\label{e:cal}
 \zp(a)=\operatorname{Re}
     \frac{\lat{(\Pz)\adj(0)P_{8,a}(e)}}
          {\lat{(\Pz)\adj(0)\Pz(e)}},
 \qquad P_a=\zp(a)\Pz .
\end{equation}
Write $\za(a)$ for the coefficient of $B_\nu$ in the
directionally calibrated site current at horizon six.
This coefficient is fixed by the one-insertion calibration
of the archive. Lemma~\ref{l:p} proves that it is real,
independent of $\nu$, and nonzero eventually. The factors
in the physical spinor convention of
\ms{864}{Eq.~(108.4)} are $Z_P=a^3\zp$ and $Z_A=a^3\za$.

For $y=x+\hat\nu$ and the link $U$ from $x$ to $y$, including
the spin seam on crossing a face of the torus, set
\begin{align}
 A^s_\nu(x)
 &=\tfrac12\big\{\bp_i(x)\gamma_\nu\gamma_5 U\psi_j(y)
     +\bp_i(y)\gamma_\nu\gamma_5 U^\dagger\psi_j(x)\big\},
       \label{e:link}\\
 G(x)&=\sum_\nu\big(A^s_\nu(x)-A^s_\nu(x-\hat\nu)\big),\nonumber\\
 G_{\site}(x)&=\tfrac12\sum_\nu\big(B_\nu(x+\hat\nu)-B_\nu(x-\hat\nu)\big).
       \label{e:site}
\end{align}
Use precisely the same detector on the two sides of each measured
ratio,
\begin{equation}\label{e:meas}
  D_a=\lat{P_a\adj(0)P_a(2e)},\qquad
  N_a=\frac{\za}{a}\lat{P_a\adj(0)G(2e)} .
\end{equation}
For $N_a^\site$ replace $G$ by $G_\site$.
The density at the calibration distance appears only in
\eqref{e:cal}. It is absent from both insertions in $D_a$
and from the detector in $N_a$.

\begin{theorem}[Ordinary Wilson pion measurement]\label{t:w}
Fix a positive path tolerance. For every sufficiently large
reference inverse coupling, there is an allowed choice of the
construction for which the following assertions hold together
for all ordered pairs of distinct flavors.
\begin{enumerate}
\item The prescribed factors $\za,\zp$ are eventually positive.
There is one $d>0$ for which $|D_a|\ge d$ eventually and
$D_a\to D(2)$.
\item Both $N_a$ and $N_a^\site$ tend to $b_{ij}D(2)$.
Consequently the real parts of either set of fifteen quotients
give all six masses by \eqref{e:fit} in the limit.
\item The subtraction in Section~\ref{s:subtract} is fixed by
one-insertion data before measuring any axial quotient. With it
the compensated Wilson remainder tends to zero against every
fixed word of calibrated spectators on compact sets of separated
positions, uniformly also after integration against bounded
families of smooth tests on common separated compact supports.
\end{enumerate}
\end{theorem}

The existence assertion retains extra estimates when choosing
the sequence inside the archived proof. We identify the
additional inputs in Sections~\ref{s:sign}--\ref{s:subtract}.
The following
separate statement applies to an arbitrary witness of the original
specification.

\begin{theorem}[A site measurement on any witness]\label{t:all}
Index the original sequence by $n$, with spacings $a_n$.
In $N_a^\site$ replace the step by $h_n=a_{k(n)}$ and divide
by $h_n$ in place of $a_n$. There is a nondecreasing integer
function $T(n)\to\infty$ such that every $k(n)\to\infty$ with
$k(n)<T(n)$ eventually has the following properties.
The step is an integer multiple of $a_n$ and $a_n\le h_n^2$
eventually. With the real factors in \eqref{e:cal} and the
original directional calibration, the new numerator tends to
$b_{ij}D(2)$ and $D_a\to D(2)$ with a common floor. With the
absolute values of the factors, the moduli of the quotients
still recover all fifteen $b_{ij}$. The signed numerator using
these positive factors has the stated limit if and only if
$\za\zp>0$ eventually for that pair.
\end{theorem}

The schedule is common to all the pairs. No numerical growth
rate for $T$ is inferred from uniform convergence alone.
Section~\ref{s:site} proves Theorem~\ref{t:all} first.
Theorem~\ref{t:w} uses additional estimates to reach the
individual lattice step and establish the sign.

\section{Calibrating a local pion}\label{s:site}

\subsection{Two facts about the field space}

\begin{lemma}[Detection at every positive time]\label{l:rp}
In the ensemble and in each phase of the target, the reflected
two-point function of a nonzero field is strictly positive
at every positive time. At any one time and for a fixed finite
list of nonzero fields there is a positive lower bound common to
all phases in the given family.
\end{lemma}
\begin{proof}
Write $d(t)$ for the reflected two-point function.
The two-by-two reflected Gram matrix at times $u,v>0$ gives
\[
  d(2u)\ge0,\qquad
  |d(u+v)|^2\le d(2u)d(2v).
\]
A zero at $t>0$ would force zeros at all times greater than
$t/2$. Repeating at $3t/4,(3/4)^2t,\ldots$ would make the
function zero for all positive times. This contradicts field
detection in \qsrc{Massive/Target/Euclidean}{\dn{Euclidean.faithful}}.
The family in \qsrc{Massive/Target/Wightman}{\dn{Vacua}} is compact,
and each of these readings is continuous on it. Take the minimum
for the finite list.
\end{proof}

\begin{lemma}[The charged lines]\label{l:p}
In the cutoff calibration the isotropic horizon-six density and
the directional axial current at a site are
\[
            P_{6,a}=\zs\Pz,\qquad A_{\nu,a}=\za B_\nu,
\]
with $\zs,\za$ real, invariant under flavor reversal and nonzero
for all sufficiently late indices. The second coefficient is the
same for all four axes. In the continuum, with $P_6$ the limit
of the first field, there is a real number $c\ne0$ such that
\begin{equation}\label{e:line}
            P_8=cP_6 .
\end{equation}
The same $c$ works in the ensemble and in every phase.
\end{lemma}
\begin{proof}
The specified flavor weight forces the two spin letters at
horizon six to be a bar of flavor $i$ and a column of flavor $j$.
The unique color contraction leaves a spin matrix. The sixteen
Clifford monomials, indexed by subsets of the four axes, have
distinct characters under the four coordinate reflections.
A reflection about any one axis preserves each averaging
profile in this calculation. Thus the calibration preserves the
individual spin lines. This calculation can also be made
using \refsrc{Oriole/Finical}{bud6} and
\refsrc{Oriole/Indigo}{shine}. Invertibility makes each
coefficient nonzero. A permutation of axes carries the current
and its averaging profile together, giving equality of the four
current coefficients.

Charge conjugation interchanges the two flavors and is linear.
Reflection adjunction also interchanges them, with a fixed
spin sign, and is antilinear. Comparing the two actions shows
that the coefficients are real and unchanged by reversing the
ordered pair. The signs in this computation follow from
\refsrc{Plateau/Crake}{woke}, \refsrc{Plateau/Crake}{yaw} and
\refsrc{Plateau/Crake}{cope}. The site identity is exact.
The local section equals the stated bilinear at the origin by
\qsrc{Massive/Target/Calibration}{\dn{SectionLaws.mesons}}.
Translation gives the same formula everywhere, since the two
spin seam signs cancel.

The target explicitly puts the field $P_8$ in the physical
level of weight six and requires it to be nonzero. The map
from the isotropic raw level six onto this space is surjective.
Lift $P_8$ and project the lift onto its flavor and reflection
characters. This can be done by averaging over the flavor
torus and over the group of reflections, with the character
removed. The image is still $P_8$ by equivariance. The lifted
line is the site pseudoscalar line just identified. Hence
$P_6\ne0$ and \eqref{e:line} holds. Applying charge conjugation
and reflection adjunction to \eqref{e:line} makes $c$ real.
The equality is in the common field space, before evaluating
in a phase.
\end{proof}

\subsection{What the reference measurement determines}

At time one put
\[
 u_a=\operatorname{Re}\frac{\lat{P_{6,a}\adj(0)P_{8,a}(e)}}
                                 {\lat{P_{6,a}\adj(0)P_{6,a}(e)}} .
\]
By Lemma~\ref{l:rp}, the denominator tends to a strictly positive
number. By Lemma~\ref{l:p}, $u_a\to c$. Cancellation of the
real factor $\zs$ gives
\begin{equation}\label{e:convert}
                 \zp=\zs u_a,\qquad P_a=u_a P_{6,a}.
\end{equation}
In particular the raw denominator in \eqref{e:cal} is eventually
nonzero. No uniform lower bound on that \emph{raw} denominator
is needed. Multiplying the calibrated correlation by $u_a$ in
each pion slot proves convergence to the $P_8$ correlation
for every fixed separated word. The convergence is uniform on
compact sets off collisions. This also applies to the adjoint
since $u_a$ is real.

For the denominator alone one can dispense even with a mixed
reading. Use the positive square root
\[
  \widehat z_P(a)=
   \sqrt{\frac{|\lat{P_{8,a}\adj(0)P_{8,a}(e)}|}
                   {|\lat{(\Pz)\adj(0)\Pz(e)}|}} .
\]
Its ratio to $|\zp(a)|$ tends to one by the same two-point
calculation. Thus it gives the same limiting reflected
denominator at every other positive separation. A square root
cannot fix the orientation of a single insertion. We use
\eqref{e:cal} for that reason.

Taken together these arguments prove convergence of $D_a$
and give a common lower bound, for example half the minimum
of the fifteen $D(2)$ and their reversed readings. One can
also include the corresponding phase minima in this choice.
The finite lattice expectations here converge to the ensemble.
We make no assertion about obtaining each phase separately
by choosing torus boundary conditions.

\subsection{One range for the whole mass fit}

\begin{proof}[Proof of Theorem~\ref{t:all}]
Put $h_k=a_k$. For $n\ge k$ the ratio $h_k/a_n$ is an integer,
since the fine ratios in
\qsrc{Massive/Target/Tower}{the scheme} are successive products
of integer strides. Each of the eight displaced sites is
therefore available exactly. At fixed sufficiently large $k$,
take $n\to\infty$ in the site numerator with step $h_k$.
The limit is
\[
  F_{ij}(k)=\sum_{\nu=1}^4
       \frac{f_\nu(2e+h_k e_\nu)-f_\nu(2e-h_k e_\nu)}{2h_k},
       \quad f_\nu(y)=S(P_8\adj(0),A_\nu(y)).
\]
As $k\to\infty$, smoothness and \eqref{e:b} give
$F_{ij}(k)\to b_{ij}D(2)$. No lattice error was differentiated
in taking this second limit.

For each sufficiently large $k$ choose $M(k)\ge k$ so that
for every $n\ge M(k)$ the error relative to $F_{ij}(k)$
is at most $h_k$ for all thirty ordered pairs, and
$a_n\le h_k^2$. Choose arbitrary finite $M(k)\ge k$ for the
remaining indices. Define
\[
          T(n)=\min\{k:M(k)>n\}.
\]
It exists, is nondecreasing and goes to infinity. Indeed a
fixed initial segment eventually lies below $n$ in its
$M$ values. Thus all the required errors go to zero whenever
$k(n)\to\infty$ below $T(n)$. Such choices exist, for example
$\max(0,T(n)-1)$. The proof uses a convergence threshold
for the undifferentiated readings at fixed shifts. Equivalently
one can bound their errors by $h_k^2/4$ before forming the
quotient. The rule does not require the measured mass.

With positive factors the numerator equals the signed
one times $\operatorname{sgn}(\za\zp)$ and the denominator
is unchanged. The limit $b_{ij}D(2)$ is strictly positive.
The assertion about the signs follows, including necessity.
Taking moduli gives the positive coefficients $b_{ij}$ for
every witness. The finite linear map \eqref{e:fit} is continuous.
\end{proof}

\point{The result so far requires no estimate for a derivative
over one lattice step. It also isolates the remaining sign
question. To measure a signed quotient with positive factors
we must obtain the relative sign from the construction.}

\subsection{An alternative using only measurements on a line}\label{s:radial}

There is an easier measurement if one needs just the masses.
Use only the component of the current pointing along the
time axis. Read it at two distances and measure the pion
two-point function between them. The following formula needs
neither a microscopic derivative nor a schedule of shrinking
steps.

\begin{cor}\label{c:line}
On every witness, put $F(t)=S(P_8\adj(0),A_e(te))$. Then
\begin{equation}\label{e:radial}
 b_{ij}=\frac{27F(3)-8F(2)}{\displaystyle\int_2^3 t^3D(t)\dd t}.
\end{equation}
Use the oriented factors of Theorem~\ref{t:all} and take
the real part of each local correlation. In the denominator
use left endpoint values at every lattice step, with weights $\int_u^{u+a} t^3\dd t$.
The weighted denominators have a common positive floor
eventually, and the lattice ratios converge to $b_{ij}$.
With absolute values of the two normalization factors, take
the modulus of the \emph{whole} ratio.
\end{cor}

\begin{proof}
The time adjoint of $P_8$ is minus the density for the reversed
pair, by \refsrc{Plateau/Crake}{yaw}. It is therefore also a
scalar under proper rotations. The \dn{psVar} and \dn{APvar}
conditions in \qsrc{Massive/Target/Physics}{the target},
together with rotation covariance of $S$, imply that
$\big(S(P_8\adj(0),A_\nu(y))\big)_\nu$ points in the direction
of $y$. Indeed every rotation fixing $y$ fixes this vector.
It equals $F(|y|)y/|y|$. Its divergence in four dimensions is
$F'(t)+3F(t)/t$ at $y=te$. Thus
\[
           (t^3 F(t))'=b_{ij}t^3D(t).
\]
Integration proves \eqref{e:radial}. The denominator is
strictly positive by Lemma~\ref{l:rp}.
Equation~\eqref{e:convert} and compact separated convergence
give both endpoint limits and uniform convergence for the
density on $[2,3]$. The sum therefore has the stated limit. Take half the
minimum of the limiting integrals over all pairs to get
a common floor. Changing to absolute factors changes both
endpoint readings by the same sign at each cutoff.
\end{proof}

This measurement has bounded sensitivity to errors in the
normalized correlations. Uniform errors of size $\epsilon$
change the numerator by at most $35\epsilon$ and the weighted
sum by at most $65\epsilon/4$, independently of the lattice
spacing. These are bounds before division. They exclude the
quadrature error.

One can also bracket the continuum integral with finitely
many values. The Gram inequality in Lemma~\ref{l:rp} gives
midpoint convexity of $D$ by the arithmetic-geometric mean
inequality, hence convexity by continuity. In each bin
$[u,v]$ write $w=\int_u^v t^3\dd t$ and
$c=w^{-1}\int_u^v t^4\dd t$. Jensen's inequality and the
chord bound give
\[
 w D(c)\ \le\ \int_u^v t^3D(t)\dd t
       \ \le\ w\frac{(v-c)D(u)+(c-u)D(v)}{v-u}.
\]
All weights and sampling points are rational for rational
endpoints. Summing and dividing the positive numerator
in \eqref{e:radial} by these two bounds in reverse order
brackets $b_{ij}$. The bracket shrinks to zero as the maximum
bin width tends to zero. This last assertion concerns
continuum data. It does not estimate the error from a finite cutoff.

\section{Positive factors on a common Wilson sequence}\label{s:sign}

This section and Section~\ref{s:subtract} use intermediate bounds
from the proof at revision \dn{53f81ca}. We give the arguments
because the signs and the extra insertions are not all part of
the final statement of that proof. The links in the text identify
the files containing the estimates. The auxiliary files named
\dn{Raw} followed by a suffix are reproduced from the pinned
archive by the verification package.

\subsection{Which choices are made together}

Keep the finite set of stencils consisting of a step in either
direction on any axis, with the bar at the root and the column
at the other end, the reversed placement, or both letters at
the other end. Use all ordered spin and flavor indices with
colors contracted after transport to the root. This is
$4\cdot2\cdot3\cdot24^2=13\,824$ entries. Each uses two spin
letters. The third placement gives a translated site bilinear
because the two color transports cancel. No new coupling is
introduced.

We use the finite-list extension of \cite{links}. In the
verification, \dn{Pion.same_history} in \dn{PionSelection} specializes
\dn{finite_stencils} to exactly this list, on a witness of the
unchanged target. For clarity, the additional requests are made
before the large reference inverse coupling is chosen.
At each horizon take the maximum of the finite support and
coefficient requests for that list and the old requests.
The scaling estimates for the resulting requests are retained
in \dn{RawBudget} and \dn{RawScope}. The proof of
\dn{raw_roam} in \dn{RawRun} first fixes an internal tolerance
$\theta>0$ with $2\theta+\theta^2\le1/2$ and within the
requested path tolerance. It fixes the pilots, the auxiliary
bounds for the pilots, and the initial stage data. For all
sufficiently large reference parameters the construction then
chooses block lengths, cutoffs and periods. In particular the
initial node $b_0$ and its stride are fixed when increasing that
parameter. All estimates below are retained on the same histories.
Subsequent extractions only restrict the lists with their
already assigned data. We take the spacetime limit at a fixed
reference inverse coupling.

\subsection{How to keep the sign through the blocks}

Let $B$ be the raw charged spin matrix for the pion or for
one axial component at horizon six, including the color
contraction. Take the isotropic profile for the pion and the
specified directional profile for the current. At a stop $j$
between the fine level $N$ and the reference level zero, take
the Taylor coefficients through weight six of the marked density
divided by the unmarked density, near the identity gauge
configuration and before integrating that stop. Use the same
profile at each stop with the corresponding number of samples.
Write $X_j$ for this label. Uniqueness is
\refsrc{Patria/Cosm}{Canvas.consensus}.

We record why these labels all lie on the same real line.
The averaging operation commutes with the four reflections and
with flavor transformations. Charge conjugation interchanges
the ordered flavors and the antilinear adjoint does so with
the fixed spin sign. Transport preserves each of these laws by
\refsrc{Patria/Orchid}{merch, rotary, debit, adjFlux}, applied
at stop $j$. Their hypotheses at the intermediate stops are
supplied by the market and its bound in
\refsrc{Sprig/Vigor}{wagers}, with base zero.
The classification of Lemma~\ref{l:p} therefore gives
\[
           X_j=d_j B,\qquad d_j\in\RR,\qquad d_N=1,\quad
                       z\,d_0=1 ,
\]
where $z$ is the corresponding coefficient $\zs$ or $\za$.
The last equality is the prescribed calibration at zero.
Nonvanishing of all the $X_j$ follows from
\refsrc{Patria/Services}{abundance}. We now need the
orientation of the real line, which nonvanishing alone
does not give.

Let $L_j$ be the stride, $u=L_j^{-1/2}$, $w$ the spin
rescaling, and $v_+,v$ the two positive spin prices at the
input and output of a step. A spin price is the number assigned
per spin letter in the coefficient norm. The estimates used in
\refsrc{Parishes/Ames}{heist} give
\begin{equation}\label{e:price}
                 1/2\le w\le 3/2,\qquad v_+\le4vw .
\end{equation}
The first inequality uses the internal tolerance band.
The input to the step consists of translates with the same
label $X_{j+1}$ and nonnegative averaging weights summing to
one, by \refsrc{Patria/Tucks}{constitution} and
\refsrc{Patria/Sunrise}{trailer}. The call to
\refsrc{Parishes/Ames}{granule} in
\refsrc{Patria/Pursues}{price_way} returns the output label,
a one-step estimate there called \dn{hs}, and its bound on
the propagated insertion. Although the last line of
\dn{price_way} drops \dn{hs}, the label in that estimate
is $X_j$ by uniqueness. Thus we can use
\refsrc{Cardinal/Homage}{TypeBeta.paid} on the actual
pair of consecutive labels. This argument applies also to
the final transition to the reference stop.

Here is the numerical content of that estimate. Let $n_6$
be the number of allowed coordinate monomials through weight
six. Put $T=\dn{tabC}$ for the step and $\eta=1/(8T)$,
as in \refsrc{Parishes/Tribute}{eps}.
In the notation of \refsrc{Parishes/Stair}{Stair},
$T=\dn{lootS}(6,4,b)$ for a nonnegative $b$. The sum
$\dn{feeS}(6,4)$ has at least one contribution $4^2$ from
a two-letter monomial. The recurrence for \dn{raiseS} starts
at one and its first increment is at least
$n_6\dn{feeS}(6,4)$. Every later increment is nonnegative.
There is at least one grade, so $T\ge16 n_6$.

The input label occupies just the grade $(6,0,2)$ in
\refsrc{Cardinal/Schools}{the decomposition by weight, gauge
degree and spin degree}. Indeed
\refsrc{Oriole/Vireo}{paired} leaves a bar and a column, and
the two minimal spin weights already sum to six. All outputs
assigned to other input grades have zero norm. For an active
coordinate $e'$ the price of a term is $v^2$ times the modulus
of its coefficient at the output, by
\refsrc{Poised/Laminas}{rank_fee}. The same-grade error and
the error of recombining the grades are each bounded by
$\eta u^6$ times the entire input norm. Consequently
\begin{align*}
 \big|v^2 d_j-u^6(vw)^2 d_{j+1}\big|\,|B_{e'}|
   \le 2\eta u^6 v_+^2 |d_{j+1}|\sum_f |B_f| .
\end{align*}
Here the auxiliary price in the main term is $vw$, while
$v_+$ enters the error. Using a largest coefficient of $B$
and \eqref{e:price} proves
\begin{equation}\label{e:gain}
    \left|\frac{d_j}{u^6 w^2d_{j+1}}-1\right|
                       \le 32\eta n_6\le\frac14 .
\end{equation}
In particular every step has positive relative sign. Multiplying
from the fine end gives $z>0$ and
\[
           a^{-3}(16/45)^N\le z\le a^{-3}(16/3)^N .
\]
The strides tend to infinity on this choice, by the
\dn{Sway.high} clause retained in \dn{Tame}. Since
$\log(1/a)=\sum_{j<N}\log L_j$, we have
$N=o(\log(1/a))$. In particular
\begin{equation}\label{e:sizes}
                 \za,\zs=a^{-3+o(1)} .
\end{equation}
No finite limit of either factor multiplied by $a^3$ is
required.

\subsection{The sign when the pseudoscalar horizon changes}

It remains possible in principle that $c$ in \eqref{e:line}
is negative. This is a separate question, even knowing that
$\zs>0$. We compare the two isotropic calibrations directly.

At weight eight use the three raw labels
\[
 E_P=\bp_i\gamma_5\psi_j,\qquad
 E_L=\sum_\nu(\partial_\nu\bp_i)\gamma_\nu\gamma_5\psi_j,
 \qquad
 E_R=\sum_\nu\bp_i\gamma_\nu\gamma_5\partial_\nu\psi_j .
\]
The derivatives here are formal spin coordinates at the
gauge root. They are the two \dn{arbor} labels of
\refsrc{Oriole/Rhea}{rose}, distinguished by the differentiated
leg. This list spans the charged pseudoscalar subspace.
The charge costs two letters, so the remaining weight allows
one derivative and no curvature. The reflection characters
fix the spin matrix for each leg, and permutations fix the
sum over axes. The three types of spin coordinates are
disjoint. This argument takes place before imposing equations
of motion.

Write $M_{8,a}$ for the isotropic mixing matrix from
\qsrc{Massive/Target/Calibration}{\dn{Calibration.mix}}.
For $Y_a=M_{8,a}^{-1}(\zs E_P)$ its physical insertion is
exactly $P_{6,a}$ at every site. Both horizons have base zero
and the same averaging profile. Testing the constant two-letter
component of the very same marked ratio at both horizons
therefore gives
\begin{equation}\label{e:Y}
                  Y_a=E_P+l_a E_L+r_a E_R .
\end{equation}
The coefficient of $E_P$ is exactly one, by the horizon-six
calibration. The possible difficulty is that $l_a,r_a$ might
grow with the inverse spacing. The following bound prevents
this.

\begin{lemma}\label{l:conversion}
There is a finite $B$ fixed before the final choice of the
reference parameter such that
$\max(|l_a|,|r_a|)\le B$ at every sufficiently late cutoff.
In the physical isotropic quotient let $E_L,E_R$ have images
$xP_8,yP_8$. For sufficiently large fixed reference parameter,
\begin{equation}\label{e:small}
                       B(|x|+|y|)<1 .
\end{equation}
\end{lemma}
\begin{proof}
Apply \refsrc{Pods/Tides}{brambles} with the horizon-six
\emph{calibrated} pion as input. Its label at the reference
stop is precisely the unscaled pion label of weight six.
The bound at this stop has price
$\dn{ridgeT}_6(b_0)$ times the norm of the label. Follow
\refsrc{Oriole/Ply}{sensesR} and
\refsrc{Parishes/Kappa}{montera} to the ratio at identity links.
Here we need the first spin moments themselves. We detail
how to bound them before the difference functional is applied
in \refsrc{Oriole/Slim}{FlourC}.

In that proof the ratio at identity links is a local term
$X$ and a summable family $Q_i$. The bound on $X$ is
\dn{hP.bill}. The individual bounds \dn{hh} and their sum
\dn{hb1} bound the remaining terms. Writing $V_2$ for the
norm called \dn{view 0 2} there, one obtains
\begin{equation}\label{e:view}
 V_2(X;v)+\sum_i V_2(Q_i;v)
       \le (\xi_6.b+\dn{ridgeT}_6(b_0))\,
                         \dn{wealth}(E_P;v).
\end{equation}
Here $v$ is the spin price at the reference stop, and $\xi_6.b$
is the pilot's bound for the bare graph. At zero gauge input
a two-letter entry with sites $p,q$ occurs in $V_2$ with
weight at least
$v^2(1+\max\{\mathrm{dist}(p),\mathrm{dist}(q)\})^2$,
using the centered lattice distances. For fixed spin and color
the map from the ordered endpoints to the pair of Grassmann
letters is injective. This is the proof of
\refsrc{Oriole/VaryL}{bud_sq} with the factor $v^2$ retained.

The linear momentum test through weight eight multiplies an
entry by at most one coordinate of one endpoint in absolute
value. All taper and seam factors have modulus at most one.
The first moment is therefore bounded by the left side of
\eqref{e:view} divided by $v^2$. The twelve nonzero entries
of the color-contracted pion matrix have modulus one, so
$\dn{wealth}(E_P;v)=12v^2$ here. Read one unit spin entry
of each differentiated blade to get
\[
             B=12(\xi_6.b+\dn{ridgeT}_6(b_0)).
\]
In particular a price depending on the reference parameter
has cancelled. The two remaining constants depend on the
pilot and initial node already fixed above. The formal proof
uses the larger, equally admissible constant
\[
  |\xi_6.b+\dn{ridgeT}_6(b_0)|\,
    \sum_{i,j}\dn{wealth}(E_P^{ij};1,1),
\]
which avoids counting nonzero spin entries.

For the other assertion, the two equation columns used in
\refsrc{Plateau/Vigor}{presence} give
\[
   E_L\longmapsto xP_8,\qquad E_R\longmapsto yP_8,\qquad
                |x|+|y|\le4(\xi+A).
\]
For the bound see \dn{hE} in \refsrc{Plateau/Hero}{signalR}.
Each of the two derivative rows has coordinate errors at most
$1/4$. The ideal equations read off $x$ and $y$ separately,
up to signs. Hence each modulus is at most
$\xi+A+(|x|+|y|)/4$, proving the displayed inequality.
The application in \refsrc{Affina/Pulsars}{pulsars} uses
$\xi=3o_B\,\dn{margPc}$ and $A=2\,\dn{cashPc}$ with $o_B$
fixed. Both quantities tend to zero in the large reference
choice by \refsrc{Affina/Monzo}{lootPc, levelUp}.
This gives \eqref{e:small} at the outset of the selected
construction.
\end{proof}

To finish, test \eqref{e:Y} on the right against $P_{8,a}\adj$
at the origin, at separation two. Subtract the $E_P$ term
before estimating. The left side tends to $D(2)/c$ and the
subtracted term to $D(2)$. The two derivative correlations
tend to $xD(2)$ and $yD(2)$. Their coefficients need only be
bounded. We obtain
\[
            |c^{-1}-1|D(2)\le B(|x|+|y|)D(2)<D(2).
\]
Thus $c>0$. This proof takes no subsequence of the derivative
coefficients. In particular $u_a$ in \eqref{e:convert} and
$\zp$ are eventually positive. Theorem~\ref{t:all} now
uses the prescribed positive factors on this sequence.

\section{Measuring a site current at the lattice spacing}\label{s:spacing}

We now take the two displacements of the site measurement
to be exactly one lattice step. The key input is available
before the last part of the proof of the existence theorem.
We retain it on the sequence of Section~\ref{s:sign}.

\begin{lemma}\label{l:step}
Let $y$ tend to $2e$ through arbitrary lattice sites. Put
\[
  B_{\nu,a}(y)=\za\,\lat{P_a\adj(0)B_\nu(y)},\qquad
  f_\nu(y)=S(P_8\adj(0),A_\nu(y)).
\]
Then
\[
  \frac{B_{\nu,a}(y+\hat\nu)-B_{\nu,a}(y)}a
       \longrightarrow \partial_\nu f_\nu(2e).
\]
The same conclusion holds for the backward difference.
\end{lemma}

\begin{proof}
\emph{The point normalization.}
The construction uses several ways to average an insertion
during the calibration. First use the point prescription
\dn{none} at both slots. Keep the subsequence supplied by
\refsrc{Fir/Chest}{signals}. At this step
\refsrc{Fir/Rings}{Sash.steer} gives convergence of the
forward difference in any one coordinate of any one slot
of a point-calibrated correlation. This holds jointly as
the spacings go to zero and the positions approach any
separated configuration. The theorem is about moving lattice
points. Restricting the sequence in the remaining steps of
the original construction preserves this conclusion. It is
recorded in \dn{Native.HasStep}.

\emph{Changing the normalization.}
Take either the horizon-six adjoint pion or one of the
axial components. The same charge and reflection argument
as in Lemma~\ref{l:p} makes the desired insertion a scalar
multiple of the point insertion at every late cutoff.
The scalar is independent of position, so it comes outside
a difference. To see it converges, pair the two insertions
in turn with the reflected point insertion at a fixed
separation. Divide the first reading by the second.
The point field is nonzero by \refsrc{Plateau/Phlox}{rate6}
for a nonzero spin matrix. Lemma~\ref{l:rp} therefore gives
a nonzero limiting denominator. Both undifferentiated
readings converge. This proves convergence of the multiplier.
It also accounts for the conjugation on the first slot.

\emph{Identifying the derivative.}
For the resulting two-point function the undifferentiated
limits are known throughout a neighborhood of the chosen
separated configuration. The forward differences have
limits there, including along every displacement tending
to the center. A difference quotient over a small fixed
coordinate segment is the average of its lattice increments,
up to rounding the endpoints to the lattice. For any error
tolerance, all increments in a sufficiently small neighborhood
at sufficiently late cutoffs are within that tolerance of
the same limit. First take the cutoff limit on a fixed segment
inside this neighborhood. Then let the segment shrink. The
limiting derivative equals the limit of the increments.
This is the argument of \refsrc{Fir/Soot}{appeared}.
Finally multiply by $u_a$ from \eqref{e:convert}.
A backward difference is the forward difference beginning
one step earlier.
\end{proof}

Averaging the two differences and summing over the four axes
proves the site assertion of Theorem~\ref{t:w} by \eqref{e:b}.
In particular we have a local measurement using only site
bilinears after calibration. Its proof needs no point-split
comparison. The forward version will serve as a reference
for the link.

\section{The breaking term at one lattice step}\label{s:subtract}

The variation of the Wilson action contains a term with the
same symmetries as a pseudoscalar. It can contribute to
a mass reading. Current and density mixing for Wilson
fermions is well established
\cite{luscher,guadagnoli,aoki}. We need a subtraction that
uses the units of this particular continuum construction.

\subsection{The exact lattice equations}

With $T_\nu$ the forward parallel shift including the spin
seam, write the dimensionless matrix of flavor $j$ as
\[
  D_j=m_j^0 I+N+R,\qquad
  N=\tfrac12\sum_\nu\gamma_\nu(T_\nu-T_\nu^\dagger),
  \qquad R=4I-\tfrac12\sum_\nu(T_\nu+T_\nu^\dagger).
\]
Here $m_j^0$ denotes a bare parameter, unrelated to the fit
except through the construction. At the acted-on site define
\begin{align*}
 \mathcal E_L&=(\bp_iD_i)_x\gamma_5\psi_j(x),&
 \mathcal E_R&=\bp_i(x)\gamma_5(D_j\psi_j)_x,\\
 U&=\mathcal E_L-m_i^0\Pz,&
 V&=\mathcal E_R-m_j^0\Pz,\\
 W&=(\bp_iR)_x\gamma_5\psi_j(x)
            +\bp_i(x)\gamma_5(R\psi_j)_x .
\end{align*}
The symbol $U$ in this list is an insertion and will only be
used as such below. Anticommuting $\gamma_5$ past the gamma
matrices and listing the two ends of each bond gives
\begin{equation}\label{e:ward}
      \mathcal E_L+\mathcal E_R
           =(m_i^0+m_j^0)\Pz+W-G .
\end{equation}
In particular the sign of the divergence agrees with
\ms{864}{Eq.~(108.2)}. The convention for a bilinear here
puts the bar first. The Grassmann matrix form used by
\qsrc{Massive/PCAC/Bare}{the formal source} puts the column
first, which reverses its sign.

Each equation insertion has zero expectation against spectators
away from the site. Vary only the column of flavor $i$ there by
$\gamma_5\psi_j$ for $\mathcal E_L$, or only the row of
flavor $j$ by $\bp_i\gamma_5$ for $\mathcal E_R$.
Both infinitesimal changes have zero trace because $i\ne j$.
In the integral with weight $\exp(-\sum\bp D\psi)$, the
expectation of the corresponding equation times a spectator
equals the expectation of the variation of that spectator.
The variation is even and acts in the given order, including for
odd spectator words. With separated anchors and fixed stencils
it is eventually zero. These statements hold before integrating
the gauge links. No inverse quark matrix is needed.
At an internal insertion the variation generally survives,
so we only discard these terms at separation.

The same argument covers the local site difference simply by
using the pair
\begin{equation}\label{e:siteW}
                 (G_\site,W_\site),\qquad W_\site=W+G_\site-G.
\end{equation}
Equation~\eqref{e:ward} is unchanged with these replacements.

\subsection{Three coefficients at the reference stop}

Write $C_{d,a}(q)$ for the local candidate of raw label $q$ before
multiplication by the mixing matrix. A point normalization in
this subsection means the averaging choice \dn{none}. The
coefficients of the following comparison are computed at the
reference stop. Both measured fields retain their original
averaging choices.

\begin{lemma}[One inserted stencil]\label{l:raw}
On the sequence of Section~\ref{s:sign}, for
$X=U,V,W,W_\site$ there are real three-component columns
$q_a(X)$ in the basis $E_P,E_L,E_R$ such that
\begin{equation}\label{e:raw}
 \sup_{\rm sep}\big|\lat{(X-C_{8,a}(q_a(X)))O_a}\big|
                   = o(a^{4+1/32}).
\end{equation}
Here $O_a$ is any fixed list of calibrated exterior fields
and the insertion may have any fixed position in the word.
The supremum is over placements in a common compact region
with a fixed positive lower bound on all separations. The
limits of these columns, and the exact column for $\Pz$, are
\[
\begin{array}{c|ccc}
 &E_P&E_L&E_R\\\hline
 \Pz &1&0&0\\
 U   &0&-1&0\\
 V   &0&0&-1\\
 W   &0&0&0\\
 W_\site &0&0&0
\end{array}
\]
The corresponding comparison for the centered link
$A^c_\nu(x)=(A^s_\nu(x)+A^s_\nu(x-\hat\nu))/2$
at horizon six is with $r_a B_\nu$ for $r_a\to1$,
with error $o(a^{3+1/32})$.
\end{lemma}

\begin{proof}
We detail how the one-stencil estimates apply. Each displayed
operator is a fixed sum of entries from the list in
Section~\ref{s:sign} and site fields at the anchor. Removing
$m_i^0\Pz,m_j^0\Pz$ before the comparison is important.
The coefficients in the remaining sums are fixed even
as the action changes.

First take one list entry $X$ and a horizon $d=6$ or $8$.
The \dn{RawClose} statement in \dn{RawData} supplies
an unscaled label $p$ for the bare Taylor test and labels
$y_a$ for the physical point comparison. If $M^0_{d,a}$
denotes the point mixing matrix, set $q_a=M^0_{d,a}y_a$.
On each zero-gauge coordinate with two spin letters the
difference between $p$ and $q_a$ tends to zero.
This statement controls coefficients in the raw basis.
In the same comparison the insertion
\[
       a^{-d/2-1/32}\big(X-C_{d,a}(q_a)\big)
\]
has a vanishing centered bound at any sufficiently late fixed
stopping level. For any prescribed separation, choose such a
stop with the support neighborhoods disjoint. The other
calibrated fields have bounded costs there by
\refsrc{Lust/Sans}{Cottage.pointsP}. The inequality
\refsrc{Dart/Palm}{oneK} estimates the joint correlation by
the centered cost times the other costs. This gives
\eqref{e:raw}, including uniformity, as in \dn{exterior}
in the file \dn{LinkUse}.

To specify the coefficients independently of the spectators,
keep the output of the one-mark calculation. At base zero
take the Taylor label of the marked to unmarked density ratio
at the identity, before the last gauge integration, with no
averaging. Apply the raw point mixing matrix to that label.
This choice is available in the proof of the preceding bound.
More precisely, \refsrc{Differ/Angled}{awards} is used by
\dn{raw_probing} in \dn{RawNeed}. It returns a label, its
\dn{Tally} identity and a coefficient bound together.
The call in \dn{RawCost} at the calibration base passes the
same identity, denoted $h_\rho$ in that proof, to the centered
estimate. The input mark there carries an auxiliary factor
$v^{-2}$. Its removal in \dn{terminal_menu} multiplies
the label by $v^2$. The error in the two-letter coordinates
then tends to zero since the same $v^2$ occurs in their
price. On the centered estimate one has $v^2\le a^{-1/32}$
eventually, by \refsrc{Dart/Gem}{faded}, against the
$a^{-d/2-1/16}$ estimate before removing the auxiliary factor.
Thus both estimates use this very choice of label. Uniqueness
of the Taylor label and linearity in the marked insertion
give a linear rule. On an actual site candidate it returns
the original raw label, by the calibration identity. In
particular $C_{8,a}(E_P)=\Pz$ exactly.

Project onto the charged flavor and the signed-axis character
of the insertion. The flavor character can be selected by a
finite grid of fifth roots on each flavor at these horizons.
For the three pseudoscalar coordinates the combined action of
charge conjugation and reflection adjunction is antilinear
and has a common sign on the three basis labels and on the
insertion. This gives real coefficients. Equivalently, average
the comparison and its transforms with those characters.
Reflections, charge conjugation and adjunction transform the
exterior into fixed calibrated words, reversing their order
when required. They preserve separation. The transformed
coefficient errors remain small because these operations
preserve the no-gauge two-spin part. This can be seen directly
on the labels in \refsrc{Plateau/Crake}{the symmetry formulas}.
The averaging does not depend on the exterior. At horizon
eight the projected space consists entirely of the three
coordinates above. At six all flips preserve the centered
link up to the character of $B_\nu$, leaving its single line.

Finally compute $p$ from
\qsrc{Massive/Target/Calibration}{the bare spin profile}.
At zero gauge input a letter displaced by $v'$ has terms
$h^3\psi(0)+h^5 v'\cdot\partial\psi(0)$ through weight five.
The link at zero gauge input is the identity. The two
opposite shifts in $R$ cancel constants against the diagonal
and cancel first derivatives against each other. In $U$ the
backward action on the bar leaves $-E_L$. In $V$ the
anticommutation with $\gamma_5$ leaves $-E_R$.
Both $G$ and $G_\site$ give $E_L+E_R$. The centered symmetric
link has leading term $B_\nu$. These facts give the table
and complete the proof.
\end{proof}

\subsection{A subtraction independent of the measurement}

Use the same notation $W$ for either choice in
\eqref{e:ward} or \eqref{e:siteW}. Form the matrix whose
columns are $E_P,q_a(U),q_a(V)$. Here $E_P$ denotes $(1,0,0)^t$.
Its determinant tends to one. Solve
\begin{equation}\label{e:solve}
        q_a(W)=\alpha E_P+\lambda q_a(U)+\eta q_a(V),
       \qquad s_a=\alpha-\lambda m_i^0-\eta m_j^0 .
\end{equation}
The three coefficients on the right tend to zero.
The number $s_a$ uses the bare action and the one-insertion
columns only. All three raw coordinates cancel in
$W-\alpha\Pz-\lambda U-\eta V$. Equivalently this same
expression is
\begin{equation}\label{e:subtract}
     W-s_a\Pz-\lambda\mathcal E_L-\eta\mathcal E_R .
\end{equation}
Apply Lemma~\ref{l:raw} before taking any limit. Only after
the cancellation discard the two equation insertions at
separation. Since $\lambda,\eta$ stay bounded, the result is
\begin{equation}\label{e:rem}
 \sup_{\rm sep}\big|\lat{(W-s_a\Pz)O_a}\big|
             =o(a^{4+1/32}).
\end{equation}
No bound on the individual derivative representatives
in physical units is required. There is also no multiplication
of a comparison error by an unknown bare mass.

Define the compensated remainder and coefficient by
\begin{equation}\label{e:tau}
 \mathcal R_a=\frac{\za}{a}(W-s_a\Pz),\qquad
 f_a=\frac{\za}{a\zp},\qquad
 \tau_a=f_a(m_i^0+m_j^0+s_a).
\end{equation}
These conventions give the subtraction coefficient
$\kappa_a=f_a s_a$ in \ms{864}{Eq.~(108.4)}. By
\eqref{e:sizes} and \eqref{e:rem}, every separated
correlation of $\mathcal R_a$ tends uniformly to zero
on the stated compact sets. The same holds for a bounded
test family by multiplying the supremum by the common bound
on absolute lattice test mass. Equation~\eqref{e:ward} now
gives the exact separated identity
\begin{equation}\label{e:basic}
       \frac{\za}{a}\lat{G(x)O_a}
       =\tau_a\lat{P_a(x)O_a}+\lat{\mathcal R_a(x)O_a}.
\end{equation}
In particular this holds with $O_a=P_a\adj(0)$ in the first
slot, since \eqref{e:convert} makes it a bounded multiple of
a fixed calibrated spectator. We still have to prove that
$\tau_a\to b_{ij}$.

\section{A bound for the link measurement}\label{s:box}

It remains to show that the coefficient $\tau_a$ obtained
from the equations has the right limit. Differentiating a
small error in a link value would lose a factor $1/a$.
We instead add the differences across a box. Only the values
on opposite faces will remain.

\begin{proof}[Completion of the proof of Theorem~\ref{t:w}]
Put $y_*=2e$ and write $y=y_*+ax$ for $x\in\ZZ^4$.
Use a fixed small physical neighborhood of $y_*$ disjoint
from the origin, enlarged slightly to allow one-step shifts.
On this neighborhood let
\[
  p(x)=\lat{P_a\adj(0)P_a(y)},\qquad
  g(x)=\frac{\za}{a}\lat{P_a\adj(0)G(y)},\qquad
  g^+(x)=\sum_\nu\frac{B_{\nu,a}(y+\hat\nu)-B_{\nu,a}(y)}a .
\]
Suppress the dependence on $a$. Set $b=b_{ij}$ and $D=D(2)$.
By Lemma~\ref{l:step} and \eqref{e:basic}, as $a\to0$ and
$a\|x\|_\infty\to0$ jointly we have
\begin{equation}\label{e:near}
   p(x)\to D,\qquad
   g^+(x)\to bD,\qquad
   g(x)-\tau_a p(x)\to0 .
\end{equation}
The last assertion does not yet bound $\tau_a$.

For a link ending at $y$, define its error relative to the
forward site measurement by
\[
  H_\nu(x)=\za\,\lat{P_a\adj(0)A^s_\nu(y-\hat\nu)}
                                    -B_{\nu,a}(y).
\]
Here and below $e_\nu$ denotes a unit vector in the integer grid.
Then
\begin{align}
  g(x)-g^+(x)&=a^{-1}\sum_\nu\big(H_\nu(x+e_\nu)-H_\nu(x)\big),
                                                        \label{e:bond}\\
  C_\nu(x)&=\tfrac12\big(H_\nu(x+e_\nu)+H_\nu(x)\big).\nonumber
\end{align}
The link contribution in $C_\nu$ is the centered link
of Lemma~\ref{l:raw}. Its comparison error after multiplying
by $\za$ goes to zero by \eqref{e:sizes}. Its comparison
coefficient $r_a$ tends to one. The two site readings in
$C_\nu$ converge uniformly to the same smooth function
$f_\nu$ there, including after a shift of one site. Thus
$\sup_{\nu,x}|C_\nu(x)|\to0$ on this fixed neighborhood.
We do not need a bound on the unaveraged $H_\nu$.

\paragraph{The finite estimate.}
Take an integer $M\ge1$. Average equally over the sixteen
translates of $\{0,\ldots,M-1\}^4$ by vectors in $\{0,1\}^4$,
counting repeated sites with multiplicity.
Equivalently, average independently over
$x_\nu=j_\nu+s_\nu$, $0\le j_\nu<M$, $s_\nu\in\{0,1\}$.
Denote the result by a bar. In the $\nu$ summand of
\eqref{e:bond}, averaging first over $s_\nu$ and then over
$j_\nu$ gives
\[
 \frac{1}{M}\sum_{j=0}^{M-1}
  \big(C_\nu(x'+(j+1)e_\nu)-C_\nu(x'+je_\nu)\big)
       =\frac{C_\nu(x'+Me_\nu)-C_\nu(x')}{M}
\]
with $x'_\nu=0$. Consequently
$|\overline{g-g^+}|\le 8R/(aM)$ when $|C_\nu|\le R$.
Suppose also that $|p-D|\le d$ and
$|g-g^+-(\tau_a-b)p|\le S$ throughout the box and its
translates. Since $|\bar p|\ge D-d$, we have
\begin{equation}\label{e:box}
       |\tau_a-b|(D-d)\le S+\frac{8R}{aM}.
\end{equation}
This inequality holds at a fixed cutoff. It does not involve
a derivative of the error. The constant $8$ is optimal with
only these bounds on the displayed box. To see this take
$p=D>0$, $g^+=bD$ and
$H_\nu(x)=R(2x_\nu-M-1)/M$.
Then $|C_\nu(x)|\le R$ for $0\le x_\nu\le M$ and
$g-g^+=8R/(aM)$. Set $\tau_a=b+8R/(aMD)$.
Equality holds with $d=S=0$. This is a sharpness example
for the difference estimate, without a claim that the
profiles come from a gauge configuration.

\paragraph{Taking limits.}
Given any $S>0$, use \eqref{e:near} to take a small physical
radius on which the two bounds above hold with $d=D/2$ and
this $S$ at every sufficiently late cutoff. Choose $h>0$
small enough that $4aM$ stays inside that radius and the
fixed neighborhood for $M=\lceil h/a\rceil$ and $a<h$.
Then $aM\ge h$ while $R\to0$. Take the upper limit in
\eqref{e:box} and then send $S$ to zero. This proves
\begin{equation}\label{e:tlimit}
                         \tau_a\longrightarrow b_{ij}.
\end{equation}
Return to \eqref{e:basic} at $x=0$ in the translated
coordinates. This proves the claimed link numerator at
the single measurement point. The box is absent from the
prescription. For the site subtraction \eqref{e:siteW},
Lemma~\ref{l:step} already gives the numerator, so
\eqref{e:basic} and $D_a\to D>0$ give the same coefficient
limit directly. The assertions about the remainder and
the common positive floor were proved above. Intersect the
eventual conditions for the finite list and apply the continuous
map \eqref{e:fit} to the real parts of the quotients.
\end{proof}

\subsection{How far the matching extends}

There are two immediate consequences. First, the same
subtracted equation works for arbitrary fixed calibrated
exterior words at separation. Equation~\eqref{e:basic}
and \eqref{e:tlimit} give the pointwise limit
$b_{ij}S(P_8(y),O)$ in the indicated slot. The proof
also permits a finite number of ordinary \emph{site}
pions and site axial currents as exterior letters, by
\eqref{e:convert} and the exact site calibration. This
covers more than one detector. It excludes a collision
with a varied spectator, where the variation term in the
finite Ward identity must be retained.

Second, with the current and density units fixed, a different
subtraction $s'_a$ in place of $s_a$ gives a vanishing
separated remainder for every such word if and only if
\begin{equation}\label{e:unique}
             f_a(s'_a-s_a)\longrightarrow0 .
\end{equation}
Sufficiency follows by boundedness of the density readings.
For necessity use $D_a$ in \eqref{e:meas}, which has a
nonzero limiting value. In particular the site and link
subtractions in \eqref{e:solve} differ by $o(1/f_a)$,
by \eqref{e:tlimit} for the two choices. This observation
allows pair-dependent factors throughout.

For completeness the unaveraged link itself has the required
separated limit in the current test. In the comparison of
$A^s_\nu$ at horizon six keep just the three reflections
transverse to $\nu$ and the charged flavor. The two possible
spin matrices are $\gamma_5$ and $\gamma_\nu\gamma_5$.
Expand $\za A^s_\nu$ in the two calibrated point fields
with these blades, plus the vanishing error.
The coefficients in the expansion are independent of
position and of the exterior but could initially be unbounded.
Averaging with the translate by $-\hat\nu$ gives the same
coefficients multiplying the averaged point fields. The
averaged link has the limit just proved. The point fields
are independent in the quotient. Indeed the full reflection
characters distinguish them, and each occurs: the directional
and isotropic image lines are nonzero and the point map
surjects onto the same level. Pair the averaged expansion
with the two reflected point fields at a fixed positive time.
The limiting matrix is positive definite by Lemma~\ref{l:rp}
applied to every nonzero linear combination. The two coefficients
therefore converge. The unaveraged expansion now has the
same limit as the averaged one by ordinary separated convergence.
This is the single-link argument of \cite{links}, applied
to the symmetric convention.

The argument proves the separated Ward comparison for the
spectators specified above. A family of cutoff-dependent
spectators with uncontrolled microscopic size is not covered.
Nor do we infer convergence of a product of two independently
subtracted insertions through a collision. Those would be
stronger assertions than the ordinary ratios asked for in Q9.

\subsection{Sensitivity of the mass measurements}

Suppose the fifteen real pair readings have errors at most
$\eta$. In \eqref{e:fit} each row has five coefficients $1/5$
and ten coefficients $-1/20$. Its absolute row sum is
$3/2$. In a difference of two rows, eight entries survive,
each of modulus $1/4$. Thus each mass has error at most
$3\eta/2$, and each difference at most $2\eta$, as in
the independent check of \cite{assessment}. Both bounds
are attained for suitable signed input errors. Since the
limiting entries are strictly positive and distinct, the
fitted ordering is eventually correct.

\begin{cor}[Both fits on the same data]\label{c:fits}
Use a selection satisfying Theorem~1 of \cite{fits}.
With the time-axis readings of Corollary~\ref{c:line},
all six components and all fifteen mass differences
eventually differ between the all-pairs fit and the exact
fit on $\{12,13,23,14,15,16\}$. The nine omitted residuals
for that list are nonzero and pairwise distinct. On each
of the $2{,}530$ invertible six-pair lists every fitted
component differs from the all-pairs answer.
\end{cor}
\begin{proof}
Corollary~\ref{c:line} holds on \emph{every} original
witness, so we apply it on the selection of \cite{fits}.
Take for instance the modulus prescription there, using
one order for each pair and copying to the reverse order.
Each difference asserted here is a fixed linear functional
of the fifteen measured numbers. Its limit is nonzero
by the cited theorem. There are finitely many such
differences, so their signs eventually agree with the
limiting signs simultaneously.
\end{proof}

This last conclusion uses the analytical estimates of
\cite{fits}. It does not require the special sequence of
Theorem~\ref{t:w} to coincide with the one in that paper.
Nor does it determine the first cutoff where all signs
have stabilized.

\section{Checks and limitations}\label{s:checks}

\subsection{An exact four-dimensional control}

The following example illustrates how different the site and
link readings can be on a fixed grid. Use an antiperiodic
$4^4$ torus. All four directions are active. The six bare
masses are $1/8,2/8,\ldots,6/8$ in lattice units. Give equal
prior weight to the identity background and to the constant
background $(I,C,H,CH)$, where
\[
  C=\begin{pmatrix}0&1&0\\0&0&1\\1&0&0\end{pmatrix},
  \qquad H=\operatorname{diag}(-1,-1,1).
\]
These are special unitary matrices with $CH\ne HC$. Weight
each background by the product of its six Wilson determinants
before normalizing. This finite example uses a two-point
gauge distribution for testing identities. The analytical
result uses the Wilson gauge integral.

For the pair $12$ the bare mass sum is $3/8$. The entries
use the raw pion at the origin and the indicated insertion
at the other site. Divide each reading by the raw pion
two-point function at the same displacement.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
 \toprule
 Displacement & $G$ & $W$ & $G_\site$ & Contact\\
 \midrule
 $0$   & $-1.2468190$& $7.2872134$&$-0.1111021$&$8.9090324$\\
 $e$   & $3.9946283$& $3.6196283$&$-0.0605805$&$0$\\
 $2e$  & $2.3415360$& $1.9665360$&$4.7886210$&$0$\\
 \bottomrule
\end{tabular}
\end{center}
Entries are lower endpoints with error less than $10^{-7}$.
The exact numbers obey $G=3/8+W-\text{Contact}$ in these
units. The first row shows why the separated argument stops
at a collision. In the second row even the signs of the two
bare divergences differ.

The calculation in \dn{four_torus.py} uses the field generated
by an eighth root of unity. Each background has $4^4$ Fourier
blocks per flavor of size twelve. The script checks the inverse
of every block against the original matrix with integer
denominators cleared. Fourier inversion gives the spin and
color contractions. For example, an insertion with matrix $M$
and endpoints $u,v$ gives
$\operatorname{tr}(\gamma_5 S_i(0,u) M S_j(v,0))$ with
$S_i=D_i^{-1}$. The adjoint sign cancels the fermion loop sign.
The test includes the origin, $e,2e$ and $(1,1,1,1)$, giving
240 identities on individual backgrounds and 120 after weighting.
All 90 separated weighted readings changed on dropping the
Wilson term. Replacing the determinant weights by equal weights
also changed all 90 ratios. The checks are exact before printing.

A second script, \dn{stencils.py}, checks the local identities
by direct spin and color matrices, including seams. It checks
the three-dimensional projection and the signs of the bare
Taylor columns. The \dn{faces.py} calculation compares the
coefficients of the two sides of the cube sum on seven sizes,
and tests the cancellation on 210 rational examples with large
individual terms. The examples of \dn{pion_sites.py} show how
a small error can survive a nearest-neighbor difference.
The synthetic examples serve only as controls.

The program \dn{box_bound.py} checks sharpness in
\eqref{e:box} for $M=1,\ldots,7$, even after adding
arbitrarily large alternating terms with sum zero across
directions. It also checks why \emph{local} control of the
denominator matters. Take $p(x)=(-1)^{\sum_\nu x_\nu}$ and
$H_\nu(x)=-ap(x)/8$. All centered errors vanish and
$g-g^+=p$. Yet $|p|=1$ everywhere and $\bar p=0$.
A lower bound on $|p|$ alone would not justify division
after averaging.

Finally \dn{radial.py} checks the weights and the two
enclosures of Section~\ref{s:radial} on 96 polynomial examples.
It includes a term proportional to $t^{-3}$ in the axial reading
to test its exact cancellation in the endpoint difference.

\subsection{Which conclusions were formalized?}

The verification package uses the namespace
\dn{ArithmeticWilson}. The statements can be read in three
steps.

\begin{enumerate}
\item \textbf{Any witness.}
\dn{Pion.everyHistory} treats Theorem~\ref{t:all}.
\dn{PionLiteral} and \dn{PionPositive} give the exact site
formulas and the sign criterion. The corollary
\dn{Pion.measured_six} applies this to
\dn{YM.Massive.interacting_six}. For the time-axis
formula, \dn{Radial.every_history} proves convergence
of the literal weighted measurements, including the fit
and common floor. It differentiates the three rotations
mixing time with a spatial coordinate. On each cell it uses
Cauchy's mean value theorem for the real flux $t^3\Re F(t)$
and $t^4/4$. The continuum brackets are a separate written
argument.
\item \textbf{One allowed choice, at the actual spacing.}
\dn{Native.pion_at_spacing} proves the signed site assertions
of Theorem~\ref{t:w}. These include positive factors, the
common floor, the numerator and denominator limits, the
ordered quotients and the six fitted limits. It retains
the original target and adds the stencil estimates on that
same sequence. The proof uses the steps in the original
construction. It does not take the sign or the difference
limit as an extra assumption. In particular
\dn{YM.Massive.native_stencils_six} supplies the inputs to
the sign argument and to Lemma~\ref{l:step}. Some selected
intermediate proofs are regenerated locally from the pinned
source with additional conclusions.
\item \textbf{The symmetric link.}
\dn{Native.pion_with_link_test} adds an implication for
the actual link. See the premises of \dn{Native.Match}
in \dn{NativeBonds}. They specify the bare masses and
scales, the separated equation, the three raw comparisons
for $U,V,W$, and uniform centered matching on a fixed
neighborhood. Given those inputs, \dn{Box.elimination}
removes the two equation directions,
\dn{Box.finite_comparison} proves \eqref{e:box} with the
convenient larger domain $\|x\|_\infty\le4M$, and
\dn{Native.comparison} proves \eqref{e:tlimit} and the
numerator limit. The ratio and fit follow in
\dn{Native.measured_link} and \dn{Native.link_transfer}.
\end{enumerate}

The verification does not construct a proof of
\dn{Native.Match} in Lean. The derivation of those inputs
from the lattice variation and the stencil estimates, including
the symmetry projection in Lemma~\ref{l:raw}, is the written
argument in Sections~\ref{s:subtract} and \ref{s:box}.
The extension to general separated exterior words is also a
written proof. Matching the entire hierarchy of ordinary
operators, identifying contact terms at internal insertions
and converting to a conventional mass scheme remain open.

\paragraph{Software.}
The verification package includes the Lean sources, generators, exact Python calculations and replay instructions. See \href{https://doi.org/10.5281/zenodo.25468036}{\nolinkurl{10.5281/zenodo.25468036}}. The files are restricted on Zenodo and available from the author.

\paragraph{Use of AI.}
OpenAI Codex (GPT-6) assisted with mathematical reasoning,
literature research, writing Lean and Python code, checking
the calculations and drafting the manuscript. The text was
primarily AI-generated.


\begin{thebibliography}{9}\small
\bibitem{archive}
OpenAI,
\href{https://github.com/yang-mills-group/OpenAI-QCD-20261104/tree/53f81cafe5cb9cd18cd0d5b49b8364cce50a0fe7/proof/YM}{Massive six-flavor QCD construction in Lean},
archived by the Yang--Mills Group, submitted 4 November 2026,
revision \dn{53f81ca}. See in particular
\qsrc{Massive/Target/Physics}{\dn{Target/Physics}} and
\qsrc{Massive/Target/Calibration}{\dn{Target/Calibration}}.

\bibitem{combined}
OpenAI, \href{https://github.com/yang-mills-group/OpenAI-informal-20261115/blob/main/continuum-yang-mills-theory.pdf}{\emph{Continuum Yang--Mills theory}},
combined manuscript received 15 November 2026, Part VI,
\ms{864}{pp.~864--865}, \ms{875}{875--878} and
\ms{923}{923} in the 1,147-page copy.

\bibitem{review}
Yang--Mills Group,
\reviewlink{docs/informal-part-VI-review-r02.pdf\#page=8}{\emph{The QCD construction, detailed review, Part VI analytic audit}},
revision 0.2, 15 November 2026, p.~8, Q9.

\bibitem{assessment}
Yang--Mills Group,
\reviewlink{docs/assessment.md}{\emph{OpenAI massive QCD assessment}},
25 November 2026, discussion of the mass fit, and
\reviewlink{docs/mass-current-normalization.md}{supplement on current and mass normalization},
revision \dn{9b29718}.

\bibitem{luscher}
M.~L\"uscher, S.~Sint, R.~Sommer and P.~Weisz,
\href{https://arxiv.org/abs/hep-lat/9605038}{Chiral symmetry and $O(a)$ improvement in lattice QCD},
arXiv:hep-lat/9605038 (1996), Sec.~6.

\bibitem{guadagnoli}
D.~Guadagnoli and S.~Simula,
\href{https://arxiv.org/abs/hep-lat/0307016}{Analysis of the axial anomaly on the lattice with $O(a)$-improved Wilson action},
arXiv:hep-lat/0307016 (2003), Eqs.~(9)--(11).

\bibitem{aoki}
S.~Aoki, O.~B\"ar and S.~R.~Sharpe,
\href{https://arxiv.org/abs/0905.0804}{Vector and axial currents in Wilson chiral perturbation theory},
arXiv:0905.0804 (2009).

\bibitem{links}
L.~Buttigan,
\href{https://hexagonmath.org/2612.04871v1}{Wilson links and local flavor currents in a six-flavor continuum limit},
Hexagon 2612.04871v1 (2026), Secs.~3--5.
\href{https://doi.org/10.5281/zenodo.25452126}{Verification software}.

\bibitem{fits}
L.~Buttigan,
\href{https://hexagonmath.org/2612.05068v1}{Comparing two quark-mass fits in six-flavor Wilson QCD},
Hexagon 2612.05068v1 (2026).
\end{thebibliography}
\end{document}